\documentclass[11pt]{article}
\usepackage[hmargin=1.04in,vmargin=.86in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,fvextra}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\providecommand{\proofunicode}{}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{03B5}{\ensuremath{\varepsilon}}
\DeclareUnicodeCharacter{03C6}{\ensuremath{\varphi}}
\DeclareUnicodeCharacter{03BE}{\ensuremath{\xi}}
\DeclareUnicodeCharacter{03B4}{\ensuremath{\delta}}
\DeclareUnicodeCharacter{03BA}{\ensuremath{\kappa}}
\DeclareUnicodeCharacter{03B8}{\ensuremath{\theta}}
\DeclareUnicodeCharacter{03C0}{\ensuremath{\pi}}
\DeclareUnicodeCharacter{03A3}{\ensuremath{\Sigma}}
\DeclareUnicodeCharacter{03A6}{\ensuremath{\Phi}}
\DeclareUnicodeCharacter{03BD}{\ensuremath{\nu}}
\DeclareUnicodeCharacter{03C4}{\ensuremath{\tau}}
\DeclareUnicodeCharacter{03C1}{\ensuremath{\rho}}
\DeclareUnicodeCharacter{2212}{\ensuremath{-}}
\DeclareUnicodeCharacter{2080}{\ensuremath{{}_{0}}}
\DeclareUnicodeCharacter{2081}{\ensuremath{{}_{1}}}
\DeclareUnicodeCharacter{2082}{\ensuremath{{}_{2}}}
\DeclareUnicodeCharacter{00B2}{\ensuremath{{}^{2}}}
\DeclareUnicodeCharacter{2229}{\ensuremath{\cap}}
\DeclareUnicodeCharacter{2032}{\ensuremath{\prime}}
\DeclareUnicodeCharacter{2264}{\ensuremath{\le}}
\DeclareUnicodeCharacter{2265}{\ensuremath{\ge}}
\DeclareUnicodeCharacter{220F}{\ensuremath{\prod}}
\DeclareUnicodeCharacter{220B}{\ensuremath{\ni}}
\DeclareUnicodeCharacter{2208}{\ensuremath{\in}}
\DeclareUnicodeCharacter{27E8}{\ensuremath{\langle}}
\DeclareUnicodeCharacter{27E9}{\ensuremath{\rangle}}
\DeclareUnicodeCharacter{221A}{\ensuremath{\surd}}
\DeclareUnicodeCharacter{00B7}{\ensuremath{\cdot}}
\DeclareUnicodeCharacter{2286}{\ensuremath{\subseteq}}
\DeclareUnicodeCharacter{00D7}{\ensuremath{\times}}
\DeclareUnicodeCharacter{2297}{\ensuremath{\otimes}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{222B}{\ensuremath{\int}}
\DeclareUnicodeCharacter{00B1}{\ensuremath{\pm}}

\usepackage[hidelinks]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Subpolynomial protocols for finite Abelian sum functions},pdfauthor={Harrison Green},pdfsubject={Revision 2.2}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\E}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\Gh}{\widehat G}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\tightlist}{\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}}

\fvset{breaklines=true,breakanywhere=true,fontsize=\small,tabsize=2}
\title{Subpolynomial protocols for finite Abelian sum functions}
\author{Harrison Green\\[-1pt]\small Purdue University\\\small\href{mailto:green989@purdue.edu}{\texttt{green989@purdue.edu}}}
\date{20 December 2026\\\small Revision 2.2}
\begin{document}
\maketitle
\begin{abstract}
Let \(G\) be a finite Abelian group and \(f:G\to\{-1,1\}\) a Boolean sign with Fourier sparsity \(s\).
We give a deterministic protocol for \(f(a+b)\) using
\(2^{O((\log_2(2+s))^{2/3})}\) bits, with a universal implied constant and no restriction on the exponent of \(G\).
For \(G=\mathbb F_2^n\), a separate argument improves the bound to
\(2^{O(\sqrt{\log_2(2+s)})}\) for both parity decision-tree depth and deterministic XOR communication.
The binary argument uses weights on representations of Fourier labels, a simultaneous decoder for sums of their pieces, and signed cancellation from \(f^2=1\).
In the binary case, a fixed batch within the same bound halves Fourier sparsity on every answer.
Companion Lean archives establish the two communication bounds; the binary square-root archive also establishes the sharper parity-depth and fixed-batch statements.
Neither rate is polylogarithmic.
\end{abstract}


\section{Results and prior work}\label{sec:intro}
Write \(\Gamma=\Gh\) additively and denote evaluation of a character \(x\) at \(a\) by \(x(a)\). We use normalized Fourier coefficients \(c_x=|G|^{-1}\sum_a f(a)\overline{x(a)}\), support \(S\), and \(s=|S|\). A query of a subgroup \(W\le\Gamma\) returns all character evaluations on \(W\), or equivalently the coset of \(W^\perp\) containing the input. Its information cost is \(\log_2|W|\). For binary groups a basis of \(W\) reads that answer in exactly \(\dim W\) parity queries.

\begin{theorem}[Finite Abelian groups: two-thirds exponent]\label{thm:main}
There is an absolute constant \(C\) such that every Boolean sign \(f\) on a finite Abelian group admits the following.
\begin{enumerate}
\item A subgroup-query algorithm of worst-case information cost at most
  \(2^{C(\log_2(2+s))^{2/3}}\). For \(s>1\), a fixed first block of at most this cost leaves at most \(\lfloor s/2\rfloor\) frequencies on every answer.
\item A two-party deterministic protocol with the same order of worst-case \emph{bit} cost for \(f(a+b)\).
\end{enumerate}
For \(G=\mathbb F_2^n\) this also bounds parity decision tree depth. The real rank of the sum matrix is exactly \(s\).
\end{theorem}

\begin{theorem}[Binary vector spaces: square-root exponent]\label{thm:binary}
Let \(f:\mathbb F_2^n\to\{-1,1\}\) have \(s\) nonzero normalized real Fourier coefficients. There is an absolute constant \(C\) such that:
\begin{enumerate}
\item A deterministic parity decision tree computes \(f\) at depth at most
\(2^{C\sqrt{\log_2(2+s)}}\).
\item A deterministic two-party protocol computes \(f(x+y)\) with at most
\(2^{C\sqrt{\log_2(2+s)}}\) bits. The real rank of its sign matrix is exactly \(s\).
\item If \(s>1\), there is a fixed space \(W\) of at most \(2^{C\sqrt{\log_2(2+s)}}\) independent parity queries such that at most \(\lfloor s/2\rfloor\) cosets of \(W\) meet the Fourier support. Thus every answer has Fourier sparsity at most \(\lfloor s/2\rfloor\).
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:binary} requires no bound on the ambient dimension, the degree, or the coefficient magnitudes. It is specific to binary groups; the general finite Abelian exponent in Theorem~\ref{thm:main} is unchanged. Appendix~\ref{app:binary} gives the binary proof and its correspondence with the Lean source.

Tsang, Wong, Xie and Zhang developed Fourier-analytic bounds for XOR parity depth; Mande and Sanyal proved an \(O(\sqrt{s})\) bound \cite{twxz,ms}. A separate, earlier development in this project formalizes \(O(s^{3/8})\) in Lean. Shengyu Zhang's degree-sensitive estimate \(O(4^d\log(2+s))\) can give a better bound in low degree \cite{zhang}. Song and Xinzhi Zhang's recent preprint treats arbitrary Boolean matrices, with a reported \(O(r^{1/3}\log^7(2r))\) bit bound \cite{songzhang}; its proof treats arbitrary matrices rather than using the signed Fourier comparison law. Jason Luo's December 2026 preprint claims a general-matrix bound of \(2^{O(\sqrt{\log(2+r)\log\log(4+r)})}\) \cite{luo}. Our results concern sum matrices only and do not rely on either general-matrix claim. It supersedes the prior \(2^{O((\log s)^{2/3}(\log\log s)^{1/3})}\) binary draft and the \(2^{O((\log s)^{3/4})}\) all-Abelian draft. The earlier qualitative sparse-self-convolution theorem is a separate result; the present Boolean argument does not assume it.

\paragraph{Proof organization.}
First we explain how to complete the theorem from a quantitative statement about equal-sum comparisons. Appendix~\ref{app:construction} gives the full construction and its probability estimates. Appendix~\ref{app:polynomial} proves the ordinary polynomial inequality used to convert the comparison statement into a bound on query cost. The stronger binary result uses different representation weights and a simultaneous decoder; its proof is in Appendix~\ref{app:binary}.

\section{The comparison theorem and query price}\label{sec:price}
For \(L=\sum_x |c_x|\) put \(p_x=|c_x|/L\), \(\sigma_x=c_x/|c_x|\), and \(\tau=\sum_x p_x^2=L^{-2}\).
For a subgroup \(W\) define its \emph{leader loss}
\[
 \ell_p(W)=1-\sum_{B\in\Gamma/W}\max_{x\in S\cap B}p_x,
\]
where empty buckets contribute zero. Its price is \(\log_2|W|/\ell_p(W)\) when \(\ell_p(W)>0\).

A comparison is an ordered pair of ordered pairs, \((x,y;z,w)\), with \(x+y=z+w\). It has the two pair orders and the side swap as symmetries. A \emph{marker} is a subset of the current sites, with equal ordinary counts on both sides of each retained comparison. Its occurrences can therefore be matched across the comparison. The profile of a site is the set of markers containing it. A single site can be in many overlapping markers.

\begin{lemma}[Adaptive comparison structure]\label{lem:structure}
Let \(p^0\) be a positive probability law on a finite subset of an Abelian group and \(J=\log_2(2/\min p^0)\). Let \(0<\eps\le1/16\). Suppose a symmetric raw comparison law has mass at least \(1-\eps\), both pair marginals dominated by \(p^0\otimes p^0\), and entries with distinct within-side labels. The two sides are either disjoint or identical as unordered pairs, with the identity matching preferred in the latter case.
After at most \(\eps\) further deletion there are retained sites \(D\) and profiles \(u(x)\) of size at most \(J/\log_2(1/\eps)\). The retained law preserves every marker count. The subgroup generated by the differences \(x-x'\) with \(u(x)=u(x')\) and \(x,x'\in D\) can be generated by \(\operatorname{poly}(J,1/\eps)\) such differences. The degree and constants of the polynomial are absolute.
\end{lemma}

The last claim counts generators chosen successively outside the preceding subgroup, rather than a basis over a field. Its proof makes two forward trajectories meet on their marked registers, processes the two resulting streams to get bounds on specified slots, and turns a symmetric collection of smooth oriented differences into an entropy bound. All probabilities before a declared normalization are raw masses. In particular, no successful adaptive trajectory is assumed stationary.

\paragraph{Character orders and a large atom.}
If \(c_x\ne0\) and \(x\) has order \(m\), cyclotomic conjugacy gives all \(\varphi(m)\) conjugate frequencies. Thus \(m\le2s^2\), since \(\varphi(m)^2/m=\prod_{p^b\parallel m}p^{b-2}(p-1)^2\ge1/2\): only the factor with \(p=2,b=1\) can be less than one. A difference of supported characters has order at most \(4s^4\). These statements hold anew for a restricted sign on a subgroup.

Let \(X=\log_2(2s)\), \(A=1024X^{2/3}\), and \(\eps=2^{-A}\). If \(\tau>\eps/16\), take two largest weights, with distinct sites \(x,y\), and put \(g=x-y\). Tied largest weights give \(\ell_p(\langle g\rangle)\ge p_x\). Otherwise conjugate symmetry makes \(x=-x\). The two ordered terms involving \(x\) at the nonzero difference \(g\) in the coefficient of \(|f|^2\) have the same phase and magnitude: they are \((x,y)\) and \((-y,x)\). The other terms must have total absolute product weight at least \(p_xp_y\). Each such product is at most \(p_y\) times its smaller weight. Charge that smaller weight to a nonleader in its \(\langle g\rangle\)-coset. A site receives at most two charges, one per position in the difference, so \(\ell_p(\langle g\rangle)\ge p_x/2\). Since \(p_x\ge\tau\), the price already has the required bound.

\paragraph{Complex phases and the small-atom case.}
Assume \(\tau\le\eps/16\). Discard weights below \(\eps/(16s)\) and let \(p^0\) be the normalized restriction. At most \(\eps/16\) of the mass was discarded, and \(J\le X+4+A\).
Take \((x,y)\) from \(p\otimes p\), and resample \((z,w)\) independently conditional on the same sum. Denote this original law by \(T_0\) and the probability of sum \(g\) by \(q_g\). The exact Fourier equation is
\[
 \E_{T_0}[\sigma_x\sigma_y\mid x+y=g]=\mathbf1_{g=0}\,\tau/q_g
 \qquad(q_g>0).
\]
Here \(q_0=\tau\). This uses aggregate phase cancellation, and does not require directly matching opposite complex phases.
Delete sum zero, repeated within-side labels, and sites dropped from \(p\). The cost is at most \(3\tau+4\eps/16<\eps\). Both raw pair marginals are dominated by \(p^0\otimes p^0\); any surviving overlap between sides means that the sides are identical. Apply Lemma~\ref{lem:structure}. The retained mass \(M\) and the original mass of the used sites obey \(p(D)\ge M\ge1-2\eps\).

Give each marker an ordinary commuting variable. Let \(Z(x)=\prod_{C\in u(x)}Z_C\) on \(D\), and \(Z(x)=0\) off \(D\). The polynomial
\[
 F=\sum_{x\in D}\sigma_xp_xZ(x)
\]
uses the original coefficients. Expand \(F^2\) as the expectation under \(T_0\) of \(\sigma_x\sigma_yZ(x)Z(y)\). Replacing the two monomials by \(Z(z)Z(w)\) changes nothing on retained comparisons. It incurs coefficient \(\ell^1\)-error at most \(2(1-M)\) on the rest. The modified expectation has norm at most \(\tau\) by conditioning on the sum in the \emph{full} law. Thus \(\norm{F^2}_1\le5\eps\).

\begin{lemma}[Coefficient norm of a square]\label{lem:square}
If an ordinary complex polynomial has total degree at most \(r\), then
\[
 \norm{F}_1^2\le 2^{16r^2}\norm{F^2}_1 .
\]
The constant is independent of the number of variables.
\end{lemma}
Appendix~\ref{app:polynomial} proves this lemma. Let \(b\) be the total original weight outside one heaviest site per used profile. If \(b<\eps\), then \(\norm F_1\ge p(D)-2b\ge1/2\). Also \(r\le J/A\le 2X^{1/3}\). The preceding bound on \(\norm{F^2}_1\) contradicts Lemma~\ref{lem:square}. Hence \(b\ge\eps\). All sites sharing a profile are in one \(W\)-coset, so \(\ell_p(W)\ge b\). Lemma~\ref{lem:structure} and the character-order bound give
\[
 \log_2|W|\le \operatorname{poly}(J,1/\eps)\,\log_2(4s^4).
\]
The quotient price is therefore at most \(K(s)=2^{O(X^{2/3})}\), chosen nondecreasing in \(s\).

\section{From a favorable answer to a worst-case protocol}\label{sec:descent}
If a bucket has total absolute coefficient weight \(h\) and largest weight \(h_*\), the mean absolute restricted coefficient over uniform answers is at most
\(\sqrt{hh_*}\le(h+h_*)/2\).
Indeed, choose one reference character in the bucket and factor out its phase. The remaining characters are distinct on the finite answer group, so the mean-square coefficient is the original sum of squares. Summing the estimate over buckets gives a favorable answer with child spectral norm at most \(L(1-\ell_p(W)/2)\).

Follow favorable answers until reaching a character. Fourier sparsity does not increase, and along a query of cost \(w\) the log norm drops by at least \(w/(2K(s))\). Since \(1\le L\le\sqrt{s}\), the total cost is at most \(K(s)\ln s\), plus at most one bit to read the final character and attain a constant cell. This establishes one favorable cell, not a worst-case statement by itself.

Lift the queries on this path into one fixed subgroup of the original dual. If the currently known subgroup of the dual is \(E\), the next query lives in \(\Gamma/E\). Replace \(E\) with the preimage \(E'\) of the new query subgroup. The index \(|E'|/|E|\) equals the number of answers, so log costs telescope without paying for high-order lifts. On the constant cell every singleton frequency bucket survives independently. Hence there is at most one singleton and there are at most \(\lfloor(s+1)/2\rfloor\) buckets on \emph{every} answer. If needed, adjoin one difference of representatives of two distinct buckets. Its order is at most \(4s^4\) and the block now halves width on every answer. Iterating gives the stated worst-case cost.

For communication, maintain both players' separate restrictions of their characters to \(E\). On enlarging \(E\) to \(E'\), each player sends one of \(|E'|/|E|\) extension indices, using at most \(\lceil\log_2(|E'|/|E|)\rceil\) bits. Both can compute the sum answer and the next query. The total worst-case bit count is at most twice the sum of the ceilings, of the same stated order. Finally the \(s\) nonzero character terms of \(f(a+b)\) have independent left and right character columns over \(\mathbb C\); complexification does not change the rank of this real matrix. This proves Theorem~\ref{thm:main}.

\paragraph{Lean verification and scope.}
The binary square-root source archive records a fresh Lean 4.32.1 rebuild of 211 project modules and a kernel replay with 81 named axiom checks. Its checked endpoints are \texttt{XorLoc.Currents.square\_pdt}, \texttt{square\_batch}, \texttt{square\_log\_rank}, and \texttt{square\_zero\_one}; these establish the tree, fixed-batch, sign-matrix and \(0/1\)-matrix conclusions, respectively. The last endpoint uses \(\operatorname{rank}(M_{0/1})+1\) inside the bound; the sign-matrix endpoint uses its real rank directly. The pinned Mathlib commit and exact natural-number statement are given in the companion replay materials.

The separate Lean 4.24.0 finite Abelian archive establishes the deterministic bit bound in terms of real sign-matrix rank and the binary two-thirds parity-depth bound through the following endpoint:
\begin{center}\small\texttt{AbelianTwoThirds.NativeCanonicalAssembly.verified\_two\_thirds}\end{center}
The base archive does not separately formalize all the general Abelian auxiliary clauses. The accompanying revision 2.0 audit supplement \texttt{XOR-v2-Lean-verification.zip} proves the exact real-rank identity, the subgroup-query algorithm, and the exact first-block guarantee for arbitrary finite Abelian groups at the two-thirds rate. Its endpoint \texttt{AbelianV2Audit.combined} has a recorded fresh kernel replay of 44,526 declarations. The clean base archive omits four experimental modules outside its unchanged 307-module import closure.

The supplement also records a fresh binary square-root build and an independent formal statement of Theorem~\ref{thm:binary}. Only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound} are reported for the audited endpoints. Revision~2.2 typesets the notation in Appendix A.5; it does not alter the Lean sources or theorem statements audited in revision~2.1. These replay records check formal statements and proof terms, not every line of the exposition or literature priority. This is a preprint, not peer review. OpenAI Codex and its research agents assisted in developing, checking, and writing the proofs.

\appendix
\section{Construction of the comparison structure}\label{app:construction}
\subsection*{A.1. Setup}
Here \(p\) denotes the reference law \(p^0\) in Lemma~\ref{lem:structure}\,, rather than the original Fourier law. Its support size is \(s_0\). We keep the same constants throughout the construction. References A.2--A.9 below are to the proof steps in this appendix.
The assumptions are invariant pair order and side swap, raw pair domination by \(p\otimes p\), and equal sums. If a comparison has identical unordered sides, prefer the identity matching of labels. This never worsens a cut or separates a token. Counts, occurrence identities, and all probability estimates use ordinary integers or real masses. The only algebra on frequency labels occurs when we take the signed difference of two stream sums.
{\proofunicode\subsection*{A.2. Constants, markers, and
stabilization}\label{a.2.-constants-markers-and-stabilization}

Set

\begin{Verbatim}
R=ceil J + 1,   alpha=eps/32,       c=alpha^{-2},
H_0=128R^2/eps,     phi=eps/(64RJ),   Q_0=ceil[32phi^{-2} ln(2/p_min)],
G=max{16R Q_0,8H_0},           xi=alpha/G,
delta=min{alpha G^{-3}, phi/(512c)},    kappa=(phi/128)^2,   theta^2=xiphi/256.           (2)
\end{Verbatim}

These parameters and the inverses of the small constants, other than
p\_min itself, are polynomial in J,1/ε. Work throughout with
unnormalized comparison weights, deleting whole unordered comparisons
(keeping their symmetries). Let m(x) be the common raw vertex marginal,
M=Σ m(x), D=\{x:m(x)\textgreater0\}, π=m/M, and P=p conditioned on D. We
will have M≥1−2ε. A current marker is a nonempty C⊆D, of original p-mass
at most G\^{}\{−3\}, with equal ordinary counts on the two sides of
every surviving comparison. A marker has an associated reversible
matching of the two sides of each comparison, linking C vertices to C
vertices. To define it, fix one preferred matching of each unordered
comparison once for all; use it if it preserves C and the only other
matching otherwise. When exactly one C occurs on each side the matching
is forced. There is one marked token of type C at each site in C, and
none elsewhere. Marked tokens move only along their own links.

Start with no markers. From time to time a new root marker will be
introduced. Its descendants are refined by cutting and by removing
unused sites, not by introducing new elements. Keep the genealogy of
every root for accounting; if subsets from different roots become
identical, treat them as one marker and apply subsequent refinements to
all identical copies. Distinct descendants of a single root are
disjoint. A matching on a surviving descendant agrees on its marked
links with the ancestral one when no links cross the split: the
one-occurrence case is forced and in the two-occurrence case both use
the preferred matching.

Stabilize by applying the following tests to exhaustion after any
introduction. All p-masses here are original, not conditional on D.

\begin{itemize}
\item
  Remove every comparison touching any used x with m(x)\textless α p\_x.
  Delete unused vertices from markers and drop empty markers, giving
  these operations priority. Cost ≤4α in total, since a site is removed
  once.
\item
  For marker C, consider its raw graph flow from the uniformly ordered
  first vertex in C to its matched opposite in C (do not divide by the
  probability of C). This is symmetric. If flow in one direction across
  some nontrivial bipartition of C is less than φ times its smaller
  p-mass, cut C there, deleting every comparison crossing this cut on
  either of its marked links. Refine C into the two new markers. Its
  cost is ≤4φ times the smaller p-mass by the two directions and two
  links. Counts are preserved on each piece. For a fixed root A, every
  site charged on a smaller side sees its descendant's p-mass at least
  halve; it is charged at most J times. Thus cuts cost at most 4φJ Σ\_A
  p(A), charging even duplicate roots separately for an upper bound.
\item
  If a comparison sends the C and C′ tokens at a common site to separate
  opposite sites and

\begin{Verbatim}
p(C cap C') > H_0 p(C)p(C'),                                     (3)
\end{Verbatim}

  remove the comparison. Test all four sites. For a fixed two distinct
  roots A,A′, their current descendants give a monotonically refining
  partition of A×A′ into rectangles, including inactive cells if needed.
  The first rectangles satisfying (3), ignoring any with an earlier
  satisfying ancestor, are disjoint. Their total product mass is at most
  p(A∩A′)/H₀, by comparing with the diagonal law (x,x) of
  x\textasciitilde p on the same rectangles. The two opposite sites of a
  deleted comparison realize that rectangle in one of their two orders.
  Original pair domination, the two orders and four tested sites give a
  total bound 8 Σ\_\{A,A′\}p(A∩A′)/H₀, allowing both root orders for
  convenience. This argument starts when both roots have been
  introduced, so roots introduced at different stages are allowed.
  Markers at the same site that differ as sets cannot be distinct
  descendants of just one common root.
\end{itemize}

These tests terminate by finiteness. Let N(x) be the number of root
introductions containing x, including roots whose descendants later
coincide or vanish. As long as N(x)≤R the three total budgets above are
at most

\begin{Verbatim}
4alpha + 4phiJR + 8R^2/H_0 <= eps/4.                                      (4)
\end{Verbatim}

Section 4 will give that bound on N throughout. The additional cost of
enforcing the new marker before each stabilization will be ≤(φ/4)Σ\_A
p(A)≤ε/256. These estimates hold at every prefix of the construction.

At stability, each marker graph is connected (including singleton cases)
and has its displayed conductance lower bound. Distinct markers C,C′
meeting at a site have p(C∩C′)≤H₀p(C)p(C′). Otherwise no comparison at
the intersection could separate their tokens by (3), so the intersection
would be invariant in both graphs and connectivity would force equality.
In particular the intersection has relative p-mass ≤1/8 in either
marker. We also have

\begin{Verbatim}
pi,P<=2p,   pi>=alpha p on D,   pi_min>=alpha p_min,
\end{Verbatim}

and either normalized ordered pair law is dominated by cπ⊗π.

\subsection*{A.3. Separation and the mass of an
intersection}\label{a.3.-separation-and-the-mass-of-an-intersection}

For any current marker C, order a retained raw comparison from (x,y) to
(z,w) by the matching for C, so z is matched to x. Divide by P(x)P(y),
fill unused mass by the identity, and add a further 1/2 probability of
identity. This is a reversible interaction on P⊗P, by the fixed
unordered matching and the side symmetry. In a real interaction keep the
actual matching information for ALL the other marks as well, whether or
not they follow C; in identity steps keep all marks on their own
registers. The one-register chain x→z when y is a fresh P helper is
reversible for P and stays in C when started there.

At stability the chain on C has conductance at least φ/4 under P
conditioned on C. Indeed its off-diagonal stationary flow under P is
half the raw flow, and p(D)≥1/2. A lazy reversible chain with
conductance h has spectral gap ≥h²/2: for a nonnegative vector supported
on at most half the stationary mass, integrate flows across thresholds
of its square and use Cauchy--Schwarz on (u−v)(u+v) to obtain Dirichlet
energy ≥(h²/2) times its squared norm. Apply separately to the positive
and negative parts about a median; their energies sum to at most the
original energy, and their squared norms sum to at least the variance.
Laziness makes all eigenvalues nonnegative. Thus, after Q fresh steps
from any point of C, the relative pointwise error from P conditioned on
C is at most exp(−Q φ²/32)/p\_min, by the L² spectral bound on the two
normalized point indicators. Singletons satisfy this directly.

If l≥2 specified distinct markers occur together, they can be separated
by actual interactions. Start at any such site with those l tokens
marked. Until all are in separate registers, pick the first group still
of size ≥2 by a fixed ordering. Follow its least token C with fresh P
helpers until this group first splits, allowing Q₀ attempts. Keep both
occupied outputs at the split; earlier unmarked outputs are released.
Other occupied registers do not participate. A stage fails with
probability ≤1/2: failure would keep the C register inside a fixed
different marker C′ of the same group after Q₀ steps, while the
unrestricted C-chain probability there is ≤(3/2)/8 by A.2 and the
preceding mixing estimate. The chain can be continued after a split just
for this comparison. All l−1 stages therefore succeed with probability
≥2\^{}\{1−l\}, uniformly in the starting point.

Preselect a successful schedule only for counting. An ordered binary
tree with l distinctly labeled leaves fixes the groups at each stage and
the two intended subgroups, by the deterministic group order and with
the followed token in the first child. Choose one split time in {[}Q₀{]}
per stage. There are ≤4\^{}\{l−1\}l! Q₀\^{}\{l−1\} schedules (the
ordered tree count is the Catalan number, also bounded by recording a
balanced parenthesis word). With a fixed schedule use Q₀ helper wires
per stage, leaving unused wires unchanged. Without the restrictions on
successful splits this is a fixed composition of reversible interactions
and wire permutations, preserving product P when all inputs have that
law. Imposing the actual scheduled split and nonsplit events only
decreases mass. To succeed on the prescribed initial markers the l
designated output wires must carry their respective names. Thus the P
mass of starting at the intersection and succeeding on this schedule is
at most ∏ P(C\_j). Summing schedules, using the lower success
probability and p(D)≥1/2 gives

\begin{Verbatim}
p( cap _{j=1}^l C_j) <= (16 Q_0)^{l-1} l! prod_j p(C_j)
                   <= G^{l-1} prod_j p(C_j)      for l<=R.           (5)
\end{Verbatim}

For l=1 equality holds in the last bound. For no common site the bound
is trivial. This calculation charges a polynomial per prescribed mark,
NOT a probability loss on a whole movement. It neither conditions fresh
helpers on the successful stop nor treats adaptive stopping as
stationarity.

\subsection*{A.4. Installing every missing rare
mode}\label{a.4.-installing-every-missing-rare-mode}

At a stable stage define the operator T by

\begin{Verbatim}
(T h)(C)=E_pi[h | C],        ||T h||^2=sum_C pi(C)(T h)(C)^2,
\end{Verbatim}

using each distinct marker once. Its operator norm is at most √R by
Jensen and incidence ≤N(x)≤R. If there are no markers take zero. Define
the normalized discrepancy

\begin{Verbatim}
d(h)=E[(h(x)+h(y)-h(z)-h(w))^2]
\end{Verbatim}

on the retained comparisons in the symmetric orders. The stopping test
is

\begin{Verbatim}
d(h)>=kappa||h||^2  for every h>=0 with pi(supp h)<=delta and ||T h||<=theta||h||. (6)
\end{Verbatim}

All function norms without a specified measure use π. If the test fails,
normalize a witness to norm one. Its threshold sets
U\_t=\{x:h(x)²\textgreater t\} have integrated π mass one. The
integrated probability that their two side counts disagree is ≤4√κ+8cδ.
Indeed replace the sum of two threshold indicators on each side by the
threshold indicator of the squared sum of its two nonnegative values. At
values b≥b′≥0 the integrated cost is 2b′²+2bb′≤4bb′. The same-side cap
gives E h(x)h(y)≤cδ. The remaining two indicators have integrated
discrepancy bounded by the expected absolute difference of the squares
of the two side sums, at most 4√κ by Cauchy--Schwarz.

We also have ∫Σ\_C π(U\_t∩C)²/π(C) dt ≤ θ², since the integral within
each C uses min(h²,h′²)≤hh′ for independent conditional samples. Remove
from U\_t each entire intersection with a marker where the relative mass
exceeds ξ. Integrated removal is ≤θ²/ξ, even for overlapping markers,
and integrated mismatch increases by at most four times that. Some
nonempty resulting U has

\begin{Verbatim}
pi(U)<=delta,    pi(U|C)<=xi for every current C,
Pr[count mismatch of U] <= (phi/4)pi(U),
\end{Verbatim}

because (4√κ+8cδ+4θ²/ξ)/(1−θ²/ξ)≤φ/4. All ratios are for π before the
new deletion. The old floors imply p(U)≤δ/α≤G\^{}\{−3\} and p(U∩C)≤ξ
p(C)/α=p(C)/G. Introduce U as a new root, deleting precisely the
mismatching comparisons before stabilization. Its raw cost is
≤(φ/4)m(U)≤(φ/4)p(U).

It remains to justify that this process does not pay for too many roots.
At each stable stage and each used x define

\begin{Verbatim}
Phi(x)=sum_{C contains x} [log_2(1/p(C))-2 log_2 G],
\end{Verbatim}

where coincident descendants count just once. Every summand is ≥log₂ G,
and by (5), Φ(x)≤log₂(1/p\_x)≤J. For the upper bound,
\(p_x\le p(\bigcap C)\le G^{l-1}\prod_C p(C)\) gives
\[
\sum_C\log_2(1/p(C))\le\log_2(1/p_x)+(l-1)\log_2 G.
\] This requires only that the number
of current marks at x is ≤R.

Suppose one root U is installed and stabilization is repeated. For a
site x surviving to the next stable stage, group its distinct old
markers by their new descendant at x. Every old marker containing x
still has exactly one such descendant. If r≥1 old markers have the same
new descendant E, then E is in their intersection, so the OLD estimate
(5) gives

\begin{Verbatim}
log_2(1/p(E))-2log_2G
   >=sum_{old in group} [log_2(1/p(C))-2log_2G] + (r-1)log_2G.       (7)
\end{Verbatim}

Thus Φ never falls. If x lies in U it increases by at least log₂ G: a
separate new descendant contributes that much, a merge with ≥2 old
markers already has that gain in (7), and a merge with just one old C
places E in U∩C of mass ≤p(C)/G.

This proves the claimed bounds inductively, without using a
not-yet-verified final overlap estimate. Initially there are no roots.
Before each introduction every used x has N(x) log₂G≤Φ(x)≤J. During the
new stabilization it has N(x)≤J/log₂G+1≤R, including if it is
subsequently removed. Removed sites never receive another root. Thus (4)
and the additional root-deletion budget hold at every intermediate
point, M stays ≥1−2ε, and (5) is available at the next stable stage. The
preceding potential comparison now establishes the next induction step.
Each new root is nonempty when introduced, so there are at most sR
introductions. The process ends with (6) and

\begin{Verbatim}
max_{x in D}|u(x)| <= J/log_2 G <= J/log_2(1/eps).                      (8)
\end{Verbatim}

All of this is existential on finite sets. No efficient method for
checking the analytic test is assumed.

\subsection*{A.5. Two independently dispersed paths with a common
end}\label{a.5.-two-independently-dispersed-paths-with-a-common-end}

It suffices for Lemma 2 to bound the length \(d\) of a greedy generating
sequence for the subgroup of all differences \(x-x'\) with \(x,x'\in D\)
and \(u(x)=u(x')\). If \(d=0\), we are done. Otherwise choose one witnessing
pair per difference chosen greedily outside the subgroup generated by its
predecessors. Give the two orientations of each pair weight \(1/(2d)\),
using \(2d\) separate indexed states if endpoints repeat. Thus the
starting state law is uniform. We will produce a symmetric sublaw of
moves of constant mass with two smooth helper streams at each source.
We may work at any fixed ordered pair of endpoints \(x,x'\); in particular
no conditional density assumption on the distribution of the profile of
\(x\) is required.

Put
\[
\begin{aligned}
Q &= \left\lceil 32\phi^{-2}\ln(16R/p_{\min})\right\rceil,
& L_0 &= \left\lceil\log_2(8R)\right\rceil,\\
B_0 &= \left\lceil RJ\right\rceil+1,
& m_0 &= RQ(L_0+B_0).
\end{aligned}
\]

At a fixed \(x\) with \(\ell=|u(x)|\), run a forward experiment with exactly
\(m_0\) fresh independent \(P\)-inputs \(A\), producing an outgoing list
\(B\) of length \(m_0+1-\ell\) and \(\ell\) terminal registers \(Z\) in a
fixed order of the marked names. If \(\ell=0\), take \(B=(x,A)\) and \(Z\)
empty. For \(\ell\ge1\), disperse all \(\ell\) tokens as in A.3 but now
allow \(L_0Q\) attempts per stage. In each successful stage keep both
registers at the split and emit the earlier unmarked outputs. All unused
attempts are fresh passthrough pairs (send the helper directly to the
outgoing list). Conditional on previous failures within a stage, each
further \(Q\) attempts fail with probability at most \(1/2\) by the same
overlap argument. Thus all stages succeed with probability at least
\(7/8\). Reject on failure, without preselecting or charging any full
schedule at this step.

Once separated, run \(B_0\) blocks, each consisting of \(Q\) fresh steps on
every occupied register using its own designated marker's routing. Emit the
unoccupied outputs. Fill any remaining spare helpers with passthrough
pairs before these blocks. At fixed \(x\), each block therefore has fixed
ordinal positions in the outgoing list. The original \(\ell\) marked tokens
of \(x\) end precisely in their designated terminal registers. At every
interaction each marker occurrence has one successor of that marker, even
if the other input has the same marker, because we use the actual
matching. In particular, no token originating at \(x\) reaches \(B\).
Each real comparison and every identity step preserves the group sum;
hence, with sums over the lists including multiplicities,
\begin{equation*}
x+\sum_{a\in A}a=\sum_{b\in B}b+\sum_{z\in Z}z. \tag{9}
\end{equation*}

Let \(\nu\) be the product of \(P\) conditioned on each of the \(\ell\)
named components, or unit mass on the empty tuple if \(\ell=0\). Let
\(F_x\) be the successful forward sublaw (without normalization). By
independently mixing each register in the last block and the single-chain
estimate of A.3,
\begin{equation*}
\tfrac34\nu(z)\le F_x[Z=z]\le2\nu(z). \tag{10}
\end{equation*}
Indeed,
\[
\tfrac78\left(1-\tfrac{1}{16R}\right)^{\ell}\ge\tfrac34,
\qquad
\left(1+\tfrac{1}{16R}\right)^{\ell}\le2.
\]
Earlier distributions and stop times need not be stationary.

Generate the analogous independent experiment at \(x'\) with primed symbols.
Its \(\nu\) is exactly the same. Keep \(Z=Z'\) and give the product sublaw
the density multiplier \(1/(4\nu(Z))\). This multiplier can exceed one. By
(10) the total factor lies between \(1/8\) and \(1\), and this paired law is
symmetric under exchanging the two paths. Its combined mass over the
\(2d\) orientations is \(\rho\ge1/8\). Use as the two initial streams
\[
\text{positive: }(A,B'),\qquad \text{negative: }(A',B).
\]
Both have length at most \(n_1=2m_0+1\). The sum of the negative stream minus
the sum of the positive stream is \(x-x'\) by (9). The paired experiment
does not ask for one adaptive path to be a reverse transition kernel.

\subsection*{A.6. Bounds on marked prescriptions before
smoothing}\label{a.6.-bounds-on-marked-prescriptions-before-smoothing}

Write w(C)=π(C), so Σ\_C w(C)≤R. For a list, a marked prescription
specifies an actual marker C on a particular ordinal position; that
position must hold a site in C. Multiple prescriptions may address the
same position with different markers, but the same (position,marker) is
never requested twice. We will bound the raw mass of simultaneous
satisfaction of any b≥1 such prescriptions by

\begin{Verbatim}
U_1^b times the product of the b references w(C),
U_1=4(m_0+1)C_0,       C_0=2G/alpha,                                  (11)
\end{Verbatim}

separately on each initial stream at each starting orientation, using
the glued law before any conditioning on success. Dummy positions cannot
supply a real marker. The allowance for several distinct markers at one
position is essential.

At a P birth, h distinct required markers cost ≤C₀\^{}h times their
reference product by (5), P≤2p and w(C)≥α p(C). The same holds for a π
birth, and for a fresh sibling conditional on an active parent it holds
with cC₀ by the same-side cap. These bounds apply also when
h\textgreater R since then the event is empty. Thus on the input A alone
the unglued cost is ≤C₀\^{}b by independence. On B alone each demanded
marked token traces to an original helper birth, never the fixed x, as
all its tokens terminate in Z. Several demands assigned to the same
helper must involve distinct markers by the no-cloning property. Fix the
assignments and drop all trajectory conditions after checking the
required marks at those independent input births. Summing assignments
gives bound {[}(m₀+1)C₀{]}\^{}b. These bounds multiply the corresponding
reference products throughout.

We need more when imposing Z=Z′. If b\textless B₀ prescribed markers
address B, then

\begin{Verbatim}
F_x[Z=z and those prescriptions] <=
            2[(m_0+1)C_0]^b nu(z) times the references.            (12)
\end{Verbatim}

For no terminal registers the unglued bound suffices. Otherwise choose a
whole terminal block containing none of the requested positions. This is
determined by their ordinals, not by a realized trajectory. For
positions before the block use the preceding ancestry bound. At every
prefix reaching the block, the l occupied registers lie in their
designated components. With fresh helpers the untouched block resets
their joint law to at most 2ν pointwise, regardless of their earlier
dependence. For all subsequent steps, ν on these registers with
independent fresh P is mapped to ν on the registers and product P on
outgoing wires. Indeed each interaction preserves P⊗P and membership in
its designated component on its own register is unchanged in both
directions. Therefore it preserves that product conditioned on the
register's required membership, and previously emitted wires are never
used again. The later B demands now cost C₀ per mark by (5), jointly
with the ν terminal density. This proves (12).

At fixed x,x′ split the positive demands between A and B′. If the latter
have fewer than B₀ marks, (12) on the second experiment cancels the
divisor ν in the gluing weight. The A bound of the first experiment
finishes (11). Otherwise discard the equality test and pay at most
\(p_{\min}^{-\ell}\le 2^{B_0}\) for the whole multiplier,
absorbed by 2 per B′ request, using both unglued bounds. Negative
demands follow by exchanging the experiments. This proves (11) despite
dependence across streams.

\subsection*{A.7. Contraction with overlapping marker
projections}\label{a.7.-contraction-with-overlapping-marker-projections}

On L²(π) let S₀ be the conditional sibling operator x→y and V the SUM of
the two conditional opposite operators x→z and x→w. These use the
normalized retained comparison, with no ordering tied to any particular
matching. They are self-adjoint. Expanding the squared sum and
difference of the two side sums gives ±V≤I+S₀ in quadratic forms and

\begin{Verbatim}
d(h)=4<h,(I+S_0-V)h>.
\end{Verbatim}

Count conservation gives T V=T(I+S₀), since V 1\_C=(I+S₀)1\_C for every
marker. We do not require T to be an orthogonal projection. For
nonnegative g of mass z₀, S₀g≤c z₀ pointwise. Set

\begin{Verbatim}
tau=kappa/128,     b_0=min(delta/2,kappa/(256c)),    L_1=64(csqrtR+1)/(thetasqrtb_0).
\end{Verbatim}

Then

\begin{Verbatim}
||T V g|| <= ||Tg|| + csqrtR z_0,
||Vg|| <= (1-tau)||g|| + L_1(||Tg||+z_0).                            (13)
\end{Verbatim}

For the second estimate truncate g to F on g\textgreater z₀/b₀, then VF
to H on VF\textgreater2z₀/b₀, setting each to zero elsewhere. Each
support has mass ≤b₀. The omitted L² contribution is ≤4z₀/√b₀ by
\textbar\textbar V\textbar\textbar≤2 and nonnegativity. If
\textbar\textbar H\textbar\textbar≤(1−τ)\textbar\textbar F\textbar\textbar,
or if \textbar\textbar Tg\textbar\textbar+c√R
z₀\textgreater θ\textbar\textbar F\textbar\textbar/8, the stated
inequality follows immediately, using
\textbar\textbar H\textbar\textbar≤2\textbar\textbar F\textbar\textbar{}
in the latter case. Otherwise in the nonzero case
u=F/\textbar\textbar F\textbar\textbar,
v=H/\textbar\textbar H\textbar\textbar{} obey ⟨u,Vv⟩\textgreater1−τ and
each has T-norm ≤θ/{[}8(1−τ){]} by positivity and the first estimate.
Therefore h=u+v has support ≤2b₀ and satisfies the T test in (6). From
−V≤I+S₀ and the sibling cap,

\begin{Verbatim}
<h,Vh> >= -||u-v||^2-4cb_0+4(1-tau) = ||h||^2-4cb_0-4tau.
\end{Verbatim}

As ⟨h,S₀h⟩≤4cb₀ and \textbar\textbar h\textbar\textbar²≥2, this gives
d(h)≤32cb₀+16τ\textless κ\textbar\textbar h\textbar\textbar²,
contradicting (6).

\subsection*{A.8. One stream operation: factorial demands and
selection}\label{a.8.-one-stream-operation-factorial-demands-and-selection}

We spell out a general operation used successively on the two streams.
At a fixed starting orientation take a sublaw of mass ≤1 on ≤n input
occurrences with a prescribed-position marker cap U₀\^{}b as in (11).
Keep the other stream as arbitrary, possibly correlated additional data.
No normalization by successful mass is used. Put

\begin{Verbatim}
q=ceil[4(n+1) log_2(128(n+1)/(rhopi_min))],     H=ceil[8(q+1)/tau],
Z_0=ceil max{8,R,n,q,H,c,G,2/alpha,L_1,1/tau,1/rho,U_0},
E=Z_0^{48},             D_0=Z_0^{72},              K=Z_0^{24}D_0.
\end{Verbatim}

In rounds 0,\ldots,H the current list has ≤2q actual occurrences and is
padded to 2q fixed ordinal positions by dummies. Initially it is the
input; n≤q. A selection based on its current law and the fixed starting
orientation freezes some letters, retains ≤q for expansion, or rejects.
The frozen letters are emitted in their own current positions, with
dummies elsewhere. For each retained parent make one independent fresh
conditional comparison given its value, sending the sibling to a
numbered slot of the opposite stream and both opposite children to the
next current list. Use retained parents in their current order. Missing
slots and all slots after stopping are filled with dummies, of label
zero and reference weight one. In the last round there is no expansion.
The children replace the parent on its stream and the sibling goes on
the other stream. The signed difference of stream sums is preserved.

\subsubsection*{Factorial demand
estimate}\label{factorial-demand-estimate}

At round t before selection let f\_j be the density relative to
π\^{}\{⊗j\} of the unnormalized expected number of ordered lists of j
DISTINCT current occurrences with prescribed values. Occurrences are
distinct even when values repeat. For each demand pattern use T in each
of its b projected positions and identity on the j−b full positions. Let
M\_t be the maximum of 1 and the L² norms of these resulting densities
divided by

\begin{Verbatim}
E^{b/2} D_0^{(j-b)/2}.
\end{Verbatim}

The projected weights are w(C)=π(C), with total ≤R. Applying T to a
density is exactly summing it on the indicated marker and dividing by
w(C), including when the markers overlap. Empty projected spaces cause
no difficulty. Removing occurrences or rejecting at selection only
decreases factorial densities pointwise. Initially M₀≤2\^{}q, for
example the full j-density is pointwise ≤(n/π\_min)\^{}j, projection
preserves this pointwise bound, and each projected coordinate costs at
most √R in norm, absorbed in √E.

Every all-projected list has normalized bound ≤1 at every round. For
prescribed marker names assign each requested token backwards to one of
n initial positions or Hq later sibling birth records (round and parent
ordinal). An assigned (birth,marker) pair cannot be used twice, since
each such token has at most one current descendant. The initial requests
thus satisfy the input cap, including multiple distinct demands at a
single position. At a sibling birth, h requested names cost ≤(c C₀)\^{}h
times the reference product by A.6. Charge these in reverse
chronological order, dropping later constraints on the trajectory and
using the fresh conditional bound, then use the input cap once. At fixed
names and assigned origins each realization supplies at most one ordered
occurrence list. Hence the all-projected factorial density is bounded
pointwise by

\begin{Verbatim}
[(n+Hq) max{U_0,c C_0}]^j.
\end{Verbatim}

The L² norm costs at most another R\^{}\{j/2\}, sufficient by the choice
of E. This calculation does not postulate independence after retention
or between marks of a single birth.

For a list with at least one full demand, group requested child
positions by their distinct parents. A parent group is a singleton or a
pair. Order parents by the first demand in their group: the unrestricted
ordered parent factorial measure already sums over their distinct
ordinals. For a singleton sum both child addresses; this is exactly V,
not two separately estimated copies. Formula (13) applied fiberwise
gives the following normalized factors:

\begin{Verbatim}
projected singleton:  1+csqrtR q/sqrtE,
full singleton:       1-tau + L_1(sqrtE+q)/sqrtD_0 <= 1-3tau/4.
\end{Verbatim}

Indeed the mass term in (13) becomes the marginal with that parent
variable integrated out; this is at most q times the next lower parent
factorial measure by extension counting after selection. The T term
demands that parent coordinate with scale √E rather than √D₀. These
bounds can be iterated: take the L² norm in the remaining variables
after applying the one-coordinate inequality, using the triangle
inequality on its scalar terms. Operators on distinct coordinates,
including projection and marginalization, commute, and all densities
remain nonnegative.

For two children charge a full parent. Under reference parent π, their
joint law is ≤cπ⊗π, so conditional Jensen gives operator norm at most √c
to the full two-child density. Each T projection increases this by at
most √R. Including both orders, even the worst normalized cost is thus

\begin{Verbatim}
2Rsqrt(cD_0)/E <= 16 Z_0^{-10}.
\end{Verbatim}

With e two-child groups there are at most (2q)\^{}\{2e\} patterns; when
e=0 at least one singleton is full. Consequently the new normalized
bound is at most

\begin{Verbatim}
M_t (1+csqrtR q/sqrtE)^{2q}
    [1-3tau/4 + sum_{e>=1} ((2q)^2*16 Z_0^{-10})^e] <= (1-tau/2)M_t.
\end{Verbatim}

For example, the series ratio is at most \(64Z_0^{-8}\), while
\(\tau\ge1/Z_0\) and the prefactor is at most \(\exp(2Z_0^{-20})\).
Together with the all-projected bound this gives
\[
 M_{t+1}\le\max\{1,(1-\tau/2)M_t\},\qquad M_H\le1.
\]

\subsubsection*{Exact residual selection}\label{exact-residual-selection}

Use the following maximal-cylinder rule. At a fixed source take the
current list law on its addresses. On the residual submeasure maximize
over nonempty subsets and prescribed letters the ratio of the cylinder
mass to K to the number of assignments times the reference product (π
for real letters, 1 for dummies). While that maximum exceeds 1 take a
maximizing cylinder and remove it from the residual. A violating
maximizer specifies no dummy, since removing such a condition only
increases the score, and dummy-only conditions cannot violate. If it has
\textgreater q assignments or this is round H, reject that piece.
Otherwise retain exactly its specified positions for expansion, freezing
the others in place. When no violations remain, freeze the entire
residual list and end those paths.

For b≥1 prescribed frozen-stream slots across all rounds, the raw mass
obeys

\begin{Verbatim}
(H+1)K^b times the reference product.                           (14)
\end{Verbatim}

To check this, before a round the sublaw of the current vector with any
earlier prescriptions imposed is dominated by K to their number times
their reference product times the unrestricted current vector law. This
holds initially. For a maximizing piece of current residual mass w₀, any
additional assignments outside its retained positions cost ≤w₀ times
their K-scaled reference product, by comparing to the extended cylinder.
Retained positions emit determinate dummies. The earlier domination
remains valid on this piece because the residual and selection depend on
the current vector only. On that piece the retained vector is fixed, so
its next list is generated by fresh randomness with no dependence on the
frozen values. This proves propagation of the domination by summing the
pieces. The terminal nonviolating residual uses its own bound without
the factor w₀; summing over its possible terminal rounds gives H+1. This
proves (14), including paths ending early.

A rejected cylinder of j assignments has full ordered value-list density
f\_j exceeding K\^{}j at its specified values. The probability mass of
the union of these events is at most the expected number of such
high-density ordered lists, at most
K\^{}\{−j\}\textbar\textbar f\_j\textbar\textbar². Using M\_t≤2\^{}q and
M\_H≤1, the total rejection cost is at most

\begin{Verbatim}
H4^q sum_{j>q}(D_0/K)^j + sum_{j>=1}(D_0/K)^j < rho/32.                  (15)
\end{Verbatim}

For instance D₀/K=Z₀\^{}\{−24\}, H≤Z₀ and ρ≥1/Z₀. This concludes the
single operation.

\subsection*{A.9. Two successive operations and the
rank}\label{a.9.-two-successive-operations-and-the-rank}

Apply A.8 to the positive stream first, with n=n₁ and U₀=U₁ of (11);
write q₁,H₁,K₁ for its parameters. The other stream now consists of its
original symbols and the first operation's sibling emissions in their
fixed indexed slots, at most n₂=n₁+q₁H₁ positions. It has the required
marker cap with U₀=max\{U₁,c C₀\}. To see this, charge each prescribed
sibling birth latest first, at cost (c C₀)\^{}h for h requested distinct
markers, dropping later restrictions. Keep the event of the initial
negative prescriptions throughout, since those symbols were sampled
before these fresh births. Bound this last event by (11). No
independence of the two original lists is needed.

Apply A.8 to the second stream with these n₂,U₀, obtaining parameters
q₂,H₂,K₂. Append its fresh siblings to the already frozen positive
stream. For a final positive prescription, charge these later slots in
reverse chronological order at cost c per real letter before using (14)
on the original frozen positive slots. The final negative prescription
uses (14) directly. Pad the two lists by dummies to common length

\begin{Verbatim}
b_1=2q_1(H_1+1)+2q_2(H_2+1).
\end{Verbatim}

For either stream, prescribing b≥1 positions now costs at most

\begin{Verbatim}
K_*^b times the reference product,
K_*=(H_1+1)(H_2+1)(K_1+K_2+c+1).
\end{Verbatim}

At each indexed starting state these are bounds on raw sublaws after
dividing by the initial state probability 1/(2d) only. Run the two
orientations on the same initial paired trajectory, with separate fresh
expansion randomness if desired. Delete both on either failure. Equation
(15) and a union bound cost ≤4ρ/32=ρ/8. The surviving directed endpoint
weights are symmetric and prescription bounds persist. Each retained
pair of streams has labels summing to the endpoint difference.

Pad without an exponential loss in b₁. Write s₀ for the size of the
original reference support. Decorate each real symbol y with
ceil(s₀π\_y) copies and the dummy with s₀ copies, uniformly
independently per position, retaining the vector labels and zero for
dummy. Thus the alphabet size N₀≤3s₀ and the prescribed-copy bound is
(k₀/N₀)\^{}b with k₀=3K\_*. For each of the b₁ slots put its marked
symbol in one uniformly chosen position among h=ceil(k₀b₁), filling
others independently uniformly from the alphabet. Use the same positions
and fillers on both streams, so cancellation gives the same signed
difference of the stream sums. Each enlarged letter is the full ordered
tuple, labeled by its sum, and the new indexed alphabet size is
M₁=N₀\^{}\{h b₁\}.

The expected outgoing competitor load at a sampled enlarged letter on
either stream is at most 2e/(2d M₁), with e Euler's number. Indeed at a
fixed original padded sample before the random fillers and positions, an
independently padded competitor matches the whole slot with probability
N₀\^{}\{−h\} when marked positions differ and N₀\^{}\{1−h\} times the
indicator of equal marked values when they coincide. Apply the
competitor prescription bound on the positions of coincidences, and sum
over them using (1−1/h+k₀/h)\^{}\{b₁\}≤e. Both competitor streams count,
and the state scale is 1/(2d). This is an expectation over the sample
padding, not a pointwise load assertion before trimming.

Discard every sample hitting combined load greater than 128e/(ρ·2d M₁)
in either enlarged letter. Markov costs at most ρ/32 in raw directed
mass. Restore endpoint symmetry by trimming the opposite total to the
smaller oriented weight, costing at most that much again. Thus at least
13ρ/16 remains.

\par}
\subsection*{A.10. Entropy bound for a subgroup chain}
Write \(g_1,\dots,g_d\) for the successively new within-profile differences chosen in A.5, and \(H_i=\langle g_1,\dots,g_i\rangle\), starting at the trivial subgroup. The zero-generator case is immediate. Let \(\mu\) be the image of the uniform indexed padded alphabet under its group label. At each oriented starting state indexed by \(i\), the two raw marginals of group labels are translates by \(g_i\) (or \(-g_i\)). By A.9 both are dominated by \(\lambda\mu/(2d)\) with \(\lambda=128e/\rho\). Hence for its outgoing mass \(m_a\),
\[
 t_i:=\sum_y\min\{\mu(y),\mu(y+g_i)\}\ge 2d m_a/\lambda .
\]
The sign of the shift does not change the overlap. Sum both orientations and then all \(i\) to get \(\sum_i t_i\ge d\rho'/\lambda\), with \(\rho'\ge13\rho/16\).

Projecting to cosets cannot decrease overlap, since a sum of minima does not exceed the minimum of the sums. In a coset of \(H_i\), translation by \(g_i\) makes one cycle on the \(H_{i-1}\)-cosets, of length at least two. For their conditional distribution \(b\), the overlap is at most \(2(1-\max b)\): each pair charges the smaller weight to an endpoint other than one chosen maximum, and at most two charges reach any endpoint. Its entropy in bits is at least \(-\log_2(\max b)\ge1-\max b\). Averaging over the \(H_i\)-cosets, the conditional entropy is at least \(t_i/2\). Thus
\[
 \log_2 M_1\ \ge\ H_2(\mu)\ \ge\sum_i H_2(Y\bmod H_{i-1}\mid Y\bmod H_i)
 \ \ge\ \frac{d\rho'}{2\lambda}.
\]
Since \(\rho\ge1/8\) and \(\log_2 M_1\) is bounded by an absolute polynomial in \(J,1/\eps\) by A.2--A.9, this proves the generator bound. The marker installation and budgets in A.2--A.4 supply the other claims of Lemma~\ref{lem:structure}. No subgroup-query cost is inferred from generator count alone: Section~\ref{sec:price} uses the character-order bound to convert that count into \(\log_2|W|\).

\section{The dimension-free coefficient-square inequality}\label{app:polynomial}
We prove Lemma~\ref{lem:square}. The zero and constant cases are immediate. Homogenize with one extra variable to exact degree \(r\ge1\); the coefficient norms of the polynomial and its square are unchanged. Set
\[
 U_\alpha=|a_\alpha|^2,\qquad V_\gamma=|[F^2]_\gamma|^2,\qquad
 C=\binom{2r}{r},\qquad q=256r^2C,\qquad B=\binom{(q+1)r}{r}.
\]
Products of the arrays mean ordinary convolution of the exponent vectors.

The pair-sum map \((Th)_\gamma=\sum_{\alpha+\beta=\gamma}h_{\alpha\beta}\) has squared Euclidean operator norm at most \(C\) by Cauchy--Schwarz in each fiber: an ordered split of a degree-\(2r\) exponent into degrees \(r,r\) is encoded by an \(r\)-subset of its indexed coordinate slots. For a coefficient vector \(z\) with \(\sum|z_\alpha|^2=1\), one has \(\|T(z\otimes z)\|_2\ge1\). For example, integrate the square and fourth power of \(\left|\sum z_\alpha w^\alpha\right|\) on the unit torus. Orthogonality gives \(\int|Z|^2=1\), and Cauchy--Schwarz gives \(\int|Z|^4\ge1\). This step does not use independence of two arbitrary vectors or the factorial norm.

Fix \(\lambda\) for which \((U^{q+1})_\lambda>0\). Take \(q+1\) independent letters from weights proportional to \(U\), condition on their total \(\lambda\), and name them \(A,B_1,\dots,B_q\). The support of \(A\) has at most \(B\) labels by the same slot encoding. Hence
\(H(A)\le\ln B\le64r^2\).
The chain rule gives some fixed \(i\) with average conditional mutual information \(I(A;B_i\mid B_{<i})\le1/(4C)\).

At a positive-probability prefix, let \(P\) be the conditional pair law, and \(Q\) the product of its marginals. The two marginals coincide by exchangeability of the unexposed letters. Associate to the pair laws the vectors \(h_{\alpha\beta}=\sqrt{P_{\alpha\beta}}\operatorname{phase}(a_\alpha)\operatorname{phase}(a_\beta)\) and \(k\) defined using \(Q\). The Hellinger estimate \(\|h-k\|_2^2\le D(P\|Q)\) in nats follows from \(-\ln u\ge1-u\) on the support of \(P\), with \(u=\sqrt{Q/P}\). Moreover \(k=z\otimes z\) for a unit vector \(z\), so \(\|Tk\|_2\ge1\). Taking the Euclidean norm also over prefixes, the triangle inequality and the preceding information bound give
\[
 \bigl(\E\|Th\|_2^2\bigr)^{1/2}
 \ge 1-\bigl(C\,\E D(P\|Q)\bigr)^{1/2}\ge\tfrac12 .
\]
For a prefix with remaining total \(\eta\),
\[
 P_{\alpha\beta}
 =\frac{U_\alpha U_\beta
             (U^{q-i})_{\eta-\alpha-\beta}}
            {(U^{q-i+2})_\eta},\qquad
 \|Th\|_2^2=\frac{(VU^{q-i})_\eta}{(U^{q-i+2})_\eta}.
\]
The denominator cancels when averaging over the prefix. A zero-weight prefix contributes no numerator, because a nonzero square coefficient has a supporting pair. Consequently
\[
 U^{q+1}\le4VU^{q-1}\qquad\text{coefficientwise}.
\]

For a nonnegative array \(R\) put \(j(R)=\sum_\alpha\sqrt{R_\alpha}\). It is submultiplicative for convolutions; when each output has at most \(B\) decompositions it is also at least the product of the two \(j\)-values divided by \(\sqrt B\), by Cauchy--Schwarz in that fiber. Peel one \(U\) twice from \(U^{q+1}\); each decomposition bound is at most \(B\). The upper comparison gives
\[
 j(U)^2j(U^{q-1})/B\le j(U^{q+1})\ \le\ 2j(V)j(U^{q-1}).
\]
Cancel the positive factor. Since \(C\le4^r\), \(q+1\le257r^2 4^r\), and
\(\binom{(q+1)r}{r}\le (e(q+1))^r\), one has
\(\log_2 B\le r\log_2(e(q+1))\le14r^2\) (using \(\log_2 r\le r-1\)).
It follows that \(j(U)^2\le2B j(V)\le2^{16r^2}j(V)\), as required.

\section{The binary square-root proof}\label{app:binary}

The integer scale is \(k\ge100\), with \(s\le 2^{k^2}\). The checked parity-tree bound at this scale is \(2^{2650000000k}\). Choosing \(k\) proportional to \(\sqrt{\log_2(2+s)}\), up to an absolute floor, gives Theorem~\ref{thm:binary}. This appendix describes the finite proof used by the pinned binary archive; the general finite Abelian argument in Appendices A and B does not require it.

\subsection{Why the proof works}\label{why-the-proof-works}

Think of a frequency as a binary sum that has several possible
representations. A rate for each available summand gives a weight to
every representation. Compare two experiments.

\begin{itemize}
\tightlist
\item
  Select two Fourier sites independently according to their squared
  coefficients divided by representation weights. Then select a short
  representation of their sum. Can we partition its positions so that
  the two partial sums give the original sites?
\item
  Project the frequencies through a map with a small kernel. Use a
  common decoder to do the analogous splitting in a larger collection of
  representations. If almost all pairs can now be split, either most
  could already be split, or the projection and extra representations
  have created enough new weight to pay for actual progress.
\end{itemize}

The signed equation \(f^2=1\) gives a quantitative deficit in the first
experiment. The decoder, together with the assumption of no progress,
gives a contradictory upper bound on that deficit. There is no
assumption that the support factors into a particular family.

\subsection{Finite representation
weights}\label{finite-representation-weights}

Write \(V\) for the frequency space, \(f\) on its dual,
\(c_x=\widehat f(x)\), and \(b_x=c_x\mathbf1_{x\ne0}\). All logarithms
in potentials are natural. Fix \[
 N=2^k,\quad S=N^k,\quad L=N^{100},\quad
 \epsilon=N^{-600},\quad m=kN^{600},\quad D=m^{4400007}.
\] Use \textbf{indexed} generators \(v_i\in V\) on an arbitrary finite
set \(I\), allowing repetitions. Put \(0\le z_i\le 1/L\),
\(z_R=\prod_{i\in R} z_i\), and \(\partial R=\sum_{i\in R}v_i\). Define
\[
 F(x)=\sum_{R\subseteq I:\partial R=x}z_R,\qquad
 W(x)=\frac{F(x)}{F(0)},\qquad
 \sigma(v,z)=\log\sum_x W(x).
\] We require \(W(x)>0\) on the support of \(b\). A subscript on \(F,W\)
indicates a change of rates. The product \(\prod_i(1+z_i\chi_{v_i})\)
has Fourier coefficients \(F\). For rates between zero and one, \[
 F(0)\ge1,\quad 0\le W\le1,\quad
 W(x+y)\ge W(x)W(y),\quad
 \sum W=\frac{\prod_i(1+z_i)}{F(0)}.                                      \tag{C.1}
\] For the correlation inequality, expand the difference of the two
correlations in two copies of the positive Fourier product, conditioning
on the difference of the two inputs. The surviving terms use factors
\((1+z_i\chi)^2\) or \(1-z_i^2\), both having nonnegative Fourier
coefficients. The factors from the two character differences are
nonnegative multiples of one character after fixing the input
difference. Averaging proves the inequality. See \texttt{Correlation.lean}.

Adding a slot of rate \(t\) at \(u\) changes \(F(x)\) to
\(F(x)+tF(x+u)\). Equation (C.1) implies \(W\) increases pointwise. The
same holds on increasing any rate, by applying the formula to the other
slots. In particular \(W(v_i)\ge z_i\). Adding slots \(a_j\) at \(u_j\)
increases \(\sigma\) by at most \(\sum_j a_j\). Its increase in the log
of the zero coefficient is at most \[
                    \sum_j a_j W_{\rm new}(u_j),                          \tag{C.2}
\] by adding them in order, using monotonicity and \(\log(1+t)\le t\).

For an endomorphism \(P:V\to V\) replace \(v_i\) by \(Pv_i\). The new
\(F\) is \(P_*F\), the sum over the fibers. Thus the new
\(W(Px)\ge W(x)\) by (C.1), and \(\sigma\) drops by \[
              \Delta_P(v,z)=\log((P_*F)(0)/F(0))
                            =\log\sum_{d\in\ker P}W(d).
\] The corresponding sign is \(t\mapsto f(t_0+P^*t)\). Averaging over
\(t_0\), its squared coefficient at \(g\) has mean
\(\sum_{Px=g} c_x^2\), by character orthogonality. It is a genuine
affine restriction with redundant variables allowed. This permits
auxiliary generators outside the projected image without any charge to
the original input. See \texttt{Push.lean} and \texttt{Affine.lean}.

\subsection{When no affordable step decreases the
potential}\label{when-no-affordable-step-decreases-the-potential}

Carry a list of generators with the sign and use \[
 Z=\sum_{b_x\ne0}\frac{b_x^2}{W(x)},\quad
 \Phi=\log(1+S^2 Z)+\frac{\sum z_i}{L}+
                                  \frac{\sigma(v,Lz)}{L^2}.              \tag{C.3}
\] It is nonnegative. Start with rate \(1/S\) on each true frequency,
which gives \(\Phi\le3+4\log S\le N^3\). At any time rates at the zero
label can be dropped, since this leaves both normalized weights
unchanged. A step can use \textbf{any} projection \(P\) with
\(\dim\ker P\le D\), one answer \(t_0\), and any new admissible slots
and rates.

Suppose we have width greater than one and potential at most the initial
allowance, but no step drops it by \(\epsilon\). Every nonzero Fourier
coefficient has magnitude at least \(1/S\). For example, project by a
random map into \(\lceil\log_2 s'\rceil\) coordinates at current width
\(s'\). A given site is isolated with positive probability by the union
bound, and its coefficient then equals up to sign a nonzero coefficient
of a sign on that smaller cube. The restrictions to that cube may have
redundant variables. The coefficient grid has spacing
\(2^{1-\lceil\log_2 s'\rceil}\) when \(s'>1\). Hence \(S^2Z\ge1\). In
the other direction (C.3) gives \(Z\le S^5\), \(\sum z_i\le N^{103}\), and
\(F(x)\ge S^{-7}\) on the nonzero support. Define \[
 Z_*=\sum_{b_x\ne0} b_x^2/F(x)=Z/F(0),\qquad q_x=b_x^2/(F(x)Z_*)
\] with zero mass off this support.

For every allowed \(P\), \[
 \Delta_P(v,Lz)<\epsilon L^2=N^{-400}.                                    \tag{C.4}
\] Indeed the expected weighted energy after projection is at most \(Z\)
and we can choose an answer attaining at most the mean. More generally
append any slots of total rate \(M'\) at rates at most \(1/L\) after
projection. Let \(W^+\) denote the new normalized weights. If on an
event \(E\) of \(q\)-sites we have either \(Px=0\) or
\(W(x)\le(1-r)W^+(Px)\) with \(0\le r\le1\), then \[
                  \tfrac12 r q(E)<2M'/L+\epsilon.                         \tag{C.5}
\] The mean energy falls by at least \(r q(E)Z\). Its contribution to
the log drop is at least \(r q(E)/2\) since \(S^2 Z\ge1\). Each of the
last two terms of (C.3) increases by at most \(M'/L\). See \texttt{Stall.lean}.

A rank-one kernel in (C.4) gives \(W_{Lz}(u)\le 2N^{-400}\) for every
\(u\ne0\). Applying (C.2) from the empty list and using the erased zero
rates gives \[
 \log F_{Lz}(0)\le N^{-196},\quad F(0)\le F_{Lz}(0)\le1+N^{-195},\quad
 F(x+y)\ge S^{-15}\quad(q_xq_y>0).                                      \tag{C.6}
\] The last inequality uses (C.1). These estimates require neither
stationarity nor a minimizer over an infinite set of possible lists.

\subsection{The signed equation forces a missed
split}\label{the-signed-equation-forces-a-missed-split}

Draw \(x,y\) independently from \(q\). Given \(d=x+y\), draw \(R\) of
boundary \(d\) with probability \(z_R/F(d)\). Write \(p\) for the
probability that \[
      |R|\le k,\qquad d\ne0,\qquad \exists T\subseteq R:\ \partial T=x.
\] We prove \(p<1-N^{-5}\).

First let \(\lambda_{xy}=F(x)F(y)/(F(0)F(x+y))\) on the relevant pairs.
By (C.1) this is at most one. At every relevant sum \(d\), \[
                \sum_{x+y=d}\lambda_{xy}\le N^3.                         \tag{C.7}
\] To see this, square the Fourier product defining \(F\). The numerator
of the sum is \(\prod(1+z_i^2)\, F_{z'}(d)\), where
\(z'_i=2z_i/(1+z_i^2)\). The product is at most two by (C.6), the
single-site bound following (C.5), and \(\sum z_i\le N^{103}\). Split the
subsets at size \(k\) to bound
\(F_{z'}(d)\le 2^kF(d)+(2/L)^kF_{Lz}(d)\le(2^k+1)F(d)\). This proves (C.7)
with slack.

Use the additive group \((\mathbb Z/3)^I\) so that adding two subset
indicators keeps the multiplicities 0, 1 and 2 distinct. On these tags
put \[
          a_R=b_{\partial R}\sqrt{z_R}/F(\partial R),\quad |R|\le k
\] and zero elsewhere, interpreting zero numerators as zero. We have
\(a_\varnothing=0\) and \(A=\sum a_R^2\le Z_*\). For any real \(t\), \[
                    \|a*a+t a\|_2^2\ge A^2.                              \tag{C.8}
\] In fact the squared norm of the convolution of two real vectors
equals the squared norm of their correlation by swapping two indices.
For \(a\) and \(a+t\delta_0\) the zero-shift correlation is \(A\).

For every short \(R\) of boundary \(d\ne0\) and ordered nonzero sites
with \(x+y=d\) put \[
                    r_{Rxy}=\frac{\sqrt{z_R}\, b_x b_y}{F(0)F(d)} .
\] Use zero elsewhere. Summing over pairs gives \(-2c_0 a_R/F(0)\)
exactly, including when the boundary is zero, by \(f^2=1\). For each
successful triple choose just one witnessing \(T\). Assign \(r_{Rxy}\)
to the entry \((T,R\setminus T)\) in the tensor \(a\otimes a\). This
assignment is injective on the nonzero contributions, preserves the sum
tag, and the assigned entry equals
\(\lambda_{xy}\,a_Ta_{R\setminus T}\). The inner product of the assigned
tensor with \(a\otimes a\) is \[
                     J=(Z_*^2/F(0))p
\] by substitution. Subtracting the assigned tensor thus leaves squared
norm at most \(A^2-J\). In particular \(J\le A^2\).

At most \(2^{2k}\) ordered pairs of short subsets give any one sum tag,
since only coordinates of multiplicity one need a choice. Summing the
remaining tensor along sum tags costs at most \(N^3\) in squared norm.
The unassigned reference terms, summed separately on each \(R\), have
squared norm at most \(N^3 (Z_*^2/F(0))(1-p)\) by (C.7) and
Cauchy--Schwarz, using the exact identity \[
        r_{Rxy}^2 = \lambda_{xy}\frac{Z_*^2}{F(0)}q_xq_y\frac{z_R}{F(d)}
\] on nonzero terms. Taking the difference of the two sums gives
\(a*a+2c_0a/F(0)\). Therefore (C.8) gives \[
 J\le A^2\le 2N^3(A^2-J)+2N^3\frac{Z_*^2}{F(0)}(1-p).
\] With \(A\le Z_*\) this implies \(p\le 4N^3(F(0)-p)\), so (C.6) proves
the claim. See \texttt{Sign.lean}, \texttt{Twice.lean} and \texttt{Bound.lean}.

\subsection{Choosing one law and grouping dependent
slots}\label{choosing-one-law-and-grouping-dependent-slots}

Let \(F_{\le k}\) retain only subsets of size at most \(k\). Use the
alphabet \[
                 \mathcal A=\{g:F_{\le k}(g)\ge S^{-200}\}.
\] It contains zero and the support of \(q\). Indeed
\(F(d)-F_{\le k}(d)\le L^{-k}F_{Lz}(d)\le2S^{-100}\). Also
\(\sum F_{\le k}\le\sum_{j=0}^k(\sum z_i)^j\le S^{105}\), so
\(|\mathcal A|\le S^{305}\). Retain short draws \(R\) all of whose
subset sums lie in \(\mathcal A\). At any relevant \(d\ne0\), the extra
discarded weight is at most \[
      \sum_{u\notin\mathcal A} F_{\le k}(u)F_{\le k}(d+u)\le S^{-95}
\] by counting one partition witnessing the failure. For \(d=0\) the
empty set alone retains at least \(1/F(0)\). Total loss after
normalization is at most \(N^{-20}\) by (C.6). Complete the retained
sublaw on short subsets to a law \(\nu\) by placing the missing mass at
the empty set.

On each retained \(R\), partition its positions into \(k\) ordered
blocks \(R_i\), with empty slots allowed. Use empty slots on all other
short subsets. Let \(\mathcal B\) contain the distinct blocks used
anywhere, including the empty block. Minimize the following finite
objective over partitions: \[
       \sum_{T\in\mathcal B} z_T+\mathbb E_{\nu}\#\{i:R_i\ne\varnothing\}.
                                                                            \tag{C.9}
\] The singleton partition shows the minimum is at most
\(1+\sum z_i+k\). For this minimizer write \[
 C(g)=\sum_{T\in\mathcal B:\partial T=g} z_T,\quad
 b'(g)=\mathbf1_{g=0}+q_g+C(g)+\sum_{i=1}^k\Pr_\nu[\partial R_i=g].
\] All of \(b'\) is supported on \(\mathcal A\) and its total is at most
\(N^{105}-1\). Add one unit of uniform mass on the alphabet and
normalize, obtaining \(\mu\) positive there and \(b'\le N^{105}\mu\).

\textbf{Simultaneous bound.} For \(Y=(\partial R_i)_{i\le k}\) every
prescribed subtuple satisfies \[
          \Pr_\nu[Y_i=g_i,\ i\in J]\le\prod_{i\in J} b'(g_i).               \tag{C.10}
\] Drop prescribed zeros since \(b'(0)\ge1\). Zero or one remaining
prescription is immediate. Otherwise, on exactly the observations
meeting the prescriptions, merge the named blocks. They are nonempty.
The second term of (C.9) decreases by at least the probability of those
observations. For each distinct newly used union choose one
decomposition into old blocks. These decompositions are distinct, and
the weight of each union is the product of the block weights. Thus the
first term increases by at most \(\prod_{i\in J} C(g_i)\), proving (C.10)
by minimality. The same bound holds for \((x,y,0,\ldots,0)\) by
independence. This step incurs no exponential loss in \(k\). See \texttt{Score.lean}, \texttt{Greedy.lean} and
\texttt{Prepare.lean}.

\subsection{A simultaneous decoder and the cost of
orientations}\label{a-simultaneous-decoder-and-the-cost-of-orientations}

The simultaneous decoder is \texttt{XorLoc.Spans.local\_lift}
(\texttt{XorSpan/Theorem.lean}).\par
\texttt{XorLoc.Currents.Difficult.decode} (\texttt{XorRoot/Budget.lean})
checks the parameters and applies the conversion in
\texttt{XorRoot/UseLift.lean}. We take alphabet
\(\mathcal A\), law \(\mu\), labels the inclusions into \(V\), tuple
length \(k\), and \(b+1=N^{600}\). Its assumptions are
\(m=k(b+1)\ge65536\), \(32\log(|\mathcal A|+1)\le m\),
\(|\mathcal A|+1\le m^k\), and \(4kN^{105}\le b+1\). They follow from
the alphabet bound above. Here and below a law off its alphabet is
extended by zero. The theorem gives

\begin{itemize}
\tightlist
\item
  a single \(P\) with \(\dim\ker P\le D\), subspaces \(U_x\), sets
  \(B_x\subseteq U_x\) of size at most \(k\) summing to \(Px\), and a
  function \(H\) on \(V\),
\item
  the estimate \(\Pr_{\mu}[U_x\cap T\ne0]\le N^{-1000}\dim T\) for every
  subspace \(T\),
\item
  for either word law in (C.10), except with probability \(N^{-20}\) for
  each, pairwise disjoint \(B\)'s whose union on \textbf{every} subset
  of positions equals \(H\) of the projected sum.
\end{itemize}

For a retained draw passing both tests, \[
                B_x\sqcup B_y = H(P(x+y))
                              = \bigsqcup_i B_{\partial R_i}.               \tag{C.11}
\] In addition \(B_{\partial R_i}=H(P\partial R_i)\) by the singleton
tests.

Define \(\eta(u)=\Pr_q[u\text{ is a nonzero subset sum of }B_x]\). Its
total is at most \(2^k\le N\). For every subspace \(T\) one has \[
        \sum_{u\in T}\eta(u)\le N^{-890}\dim T,                             \tag{C.12}
\] because there are at most \(N\) options at each site, any nonzero
option in \(T\) forces \(U_x\cap T\ne0\), and \(q\le N^{105}\mu\).

Put \(\bar\mu=P_*\mu\). For each \(g\) with \(|H(g)|\le k\), consider
all nonzero subset sums \(u\) of \(H(g)\). Except on a set of pairs
\(x,y\) of \(q^2\)-mass at most \(N^{-13}\), the following holds
simultaneously. If \(u\) is an option of \(B_x\) and \(g+u\) one of
\(B_y\), then \[
                     \bar\mu(g)\le N^{14}\eta(u)\eta(g+u).                  \tag{C.13}
\] Indeed a violating pair of options for fixed \(g,u\) has probability
less than \(\bar\mu(g)/N^{14}\) by independence. Sum over at most \(N\)
options per \(g\) and then over \(g\). This is an unconditional estimate
without conditioning on decoding. See \texttt{Budget.lean}, \texttt{Rates.lean} and
\texttt{Orient.lean}.

\subsection{Paying for extra
representations}\label{paying-for-extra-representations}

After projection by \(P\), keep the original slots and append one slot
for each pair \((i,u)\in[k]\times V\), labelled \(u\) and of rate
\(a_{iu}=N^{75}\eta(u)\). Indexing the copies by \(i\) lets us read off
which positions were split. These are auxiliary weights, with no
requirement to query all their labels. By (C.12), the total appended rate
is at most \(N^{77}\), each rate is at most \(1/L\), and the sum of
appended rates in any \(T\) is at most \(N^{-800}\dim T\). Write
\(F^+,W^+\) for the resulting weights.

\textbf{A bound on normalization.} For any list of total rate \(M\),
with all rates in \([0,1]\), and \(0<t\le1/2\), there exists \(T\) of
dimension at most \(M/t\) such that \(W(u)\le2t\) off \(T\). Minimize
\(\sigma\) after projection by \(T\), plus \(t\dim T\). The zero space
gives value at most \(M\). Enlarging a minimizing \(T\) by one outside
\(u\) would save at least \(\log(1+W(u))\) by projection monotonicity,
so \(W(u)\le e^t-1\). Apply this to the enlarged list with
\(t=N^{-200}\). The dimension is at most \(N^{304}\). In (C.2), pay the
total appended rate in \(T\) and at most \(2tN^{77}\) outside. Together
with (C.4) and (C.6) this shows \[
                     F^+(0)\le1+N^{-100}.
\] The minimizing space here is used only to estimate a sum.

\textbf{Stability on the original sites.} For all but \(N^{-14}\) of the
\(q\)-mass, \[
                    Px\ne0,\qquad F^+(Px)\le(1+N^{-7})F(x).               \tag{C.14}
\] Indeed failure satisfies the hypothesis of (C.5) with \(r=N^{-8}\) by
the bound on \(F^+(0)\). Using \(M'\le N^{77}\) gives the assertion. See
\texttt{Heavy.lean}, \texttt{BankReturn.lean} and \texttt{Bought.lean}.

\subsection{Counting missed splits without paying for the
partition}\label{counting-missed-splits-without-paying-for-the-partition}

Fix sites \(x,y\) satisfying the pair decoder test, (C.13) and (C.14) for
both sites. In particular \(x\ne y\), because equal sites would have
equal, nonempty, disjoint sets of pieces. Take any retained \(R\) of
boundary \(d=x+y\) passing the word decoder test. Write
\(g_i=P\partial R_i\). By (C.11), split \(H(g_i)\) by intersection with
\(B_x\) and \(B_y\). Write \(u_i,w_i\) for the respective partial sums.
Then \(u_i+w_i=g_i\), \(\sum_i u_i=Px\) and \(\sum_i w_i=Py\).

When \(u_i=0\), place the entire block \(R_i\) on the right. Otherwise
if \(w_i=0\), place it on the left. At the remaining indices \(J\), use
one extra slot \((i,u_i)\) on the left and one \((i,w_i)\) on the right.
For each of these indices the sum of the weights of \textbf{all distinct
eligible blocks} is bounded by \[
 \sum_{\substack{T\in\mathcal B\\P\partial T=g_i}}z_T
        \le N^{105}\bar\mu(g_i)\le N^{119}\eta(u_i)\eta(w_i)
        \le a_{i u_i} a_{i w_i}.                                          \tag{C.15}
\] This uses (C.13) for the same \(H(g_i)\) as in (C.11).

The output is a pair of subsets of the enlarged slots representing
\(Px,Py\). For any fixed output, the original slots on the left and
right are known, as are \(J\) and all the designated sums there. Given
also the original blocks at those indices we recover \(R\) by union.
Thus the total \(z_R\) over all preimages is at most the weight of the
output. To check this, multiply the weights of the two sets of unchanged
slots by the product of the sums in (C.15), allowing arbitrary
combinations of eligible blocks. The actual blocks are disjoint on each
observation. The enlargement of the sum to all combinations only adds
nonnegative terms. No factor counts the possible partitions of the
unchanged slots.

If \(R\) misses the original split then its output is outside the set of
\textbf{all} pairs of original subsets representing \(x,y\). For a pair
with no extras, the first such subset would itself witness success. All
original pairs, including overlapping ones, contribute \(F(x)F(y)\) to
the enlarged product. Consequently the total weight of the retained,
decoded failures, for this fixed \(x,y\), is at most \[
 \begin{aligned}
    F^+(Px)F^+(Py)-F(x)F(y)
     &\le ((1+N^{-7})^2-1)F(x)F(y)\\
     &\le N^{-6} F(d),
 \end{aligned}
\] using (C.1), (C.6) and (C.14). See \texttt{Bridge.lean}, \texttt{Bin.lean}, \texttt{Count.lean} and \texttt{Stable.lean}.

After dividing by \(F(d)\) and restoring all the bad events, we obtain
\[
            1-p\le N^{-20}+N^{-20}+N^{-12}+N^{-6}\le N^{-5}.
\] The \(N^{-12}\) term includes both unstable sites, the orientation
test and the failed pair decoder test. This contradicts Section C.4. Thus at
every width greater than one under the allowance, some step decreases
(C.3) by at least \(\epsilon\).

\subsection{From a favorable path to a
tree}\label{from-a-favorable-path-to-a-tree}

There are at most \(N^{603}\) such steps before the remaining sign has
width one. A final character costs at most one parity. The composite of
the affine maps has image codimension at most the sum of their kernel
dimensions, by rank-nullity. The resulting constant affine restriction
costs at most \(N^{603}D+1\) queries on the original input, even if the
intermediate maps used different redundant coordinates. Query its normal
space as one batch. On the constant answer there can be at most one
original singleton bucket, since each singleton has a nonzero
coefficient on every answer. Therefore the occupied bucket count, which
is independent of the answer, is at most \(\lfloor(s'+1)/2\rfloor\) at
current width \(s'\). In the odd case buy one more occupied difference
if necessary to obtain \(\lfloor s'/2\rfloor\). Every branch now has
that sparsity bound. Restart with the trial rates of Section C.3 and the same
ceiling \(S\). At most \(k^2\) halvings and one final parity suffice.

The exact upper bound on depth is \[
             k^2(N^{603}D+2)+1 \le 2^{2650000000 k}.
\] The sign matrix of an XOR function has real rank \(s\) by Fourier
diagonalization. Communicating both local answers costs at most two bits
per parity. For a \(0/1\) matrix of rank \(r\), the converted sign
matrix has rank at most \(r+1\). The statements for signs, the fixed
batch and the two communication conventions are checked in \texttt{Asymptotic.lean} and \texttt{Xor.lean}.

\subsection{What remains for polylogarithmic
depth}\label{what-remains-for-polylogarithmic-depth}

The grouping objective in (C.9) and the exact charge in (C.15) are
polynomial operations on the \emph{parameters} of the proof. They are
existence arguments and imply no efficient construction algorithm. There
are two substantial analytic costs left when one wants \(N\) polynomial
in \(\log s\) and word length \(k\) of order \(\log s/\log\log s\).

\begin{itemize}
\tightlist
\item
  In Section C.4 the tagged square uses up to \(4^k\) decompositions and the
  comparison uses a convolution weight of order \(2^k\). One would need
  a different lower bound on the split deficit or a better way to charge
  the errors in this signed comparison.
\item
  In Sections C.6--C.7 a site can supply \(2^k\) partial sums. Their number affects
  both the total rate of the extra slots and the simultaneous estimate
  (C.13). Controlling the actual orientations selected by the comparison
  could avoid this loss.
\end{itemize}

Either improvement alone would leave the other obstruction. None of the
results here proves the polylogarithmic conjecture.


\begin{thebibliography}{10}
\small
\bibitem{luo} J.~Luo. A subpolynomial bound for the log-rank problem. \href{https://hexagonmath.org/2612.02635v1}{Hexagon 2612.02635v1}, 16 December 2026.
\bibitem{ms} N.~S. Mande and S.~Sanyal. On parity decision trees for Fourier-sparse Boolean functions. \emph{ACM Transactions on Computation Theory} 16(2), 2024. \href{https://arxiv.org/abs/2008.00266}{arXiv:2008.00266}.
\bibitem{songzhang} Z.~Song and X.~Zhang. Communication is bounded by cubic root of rank. \href{https://hexagonmath.org/pdf/2612.01226v1}{Hexagon 2612.01226v1}, 2026.
\bibitem{twxz} H.~Y. Tsang, C.~H. Wong, N.~Xie and S.~Zhang. Fourier sparsity, spectral norm, and the log-rank conjecture. FOCS, 2013. \href{https://arxiv.org/abs/1304.1245}{arXiv:1304.1245}.
\bibitem{zhang} S.~Zhang. Parity decision trees of depth \(O(4^d\log\|\widehat f\|_1)\) for Boolean functions of \(\mathbb F_2\)-degree \(d\). \href{https://arxiv.org/abs/2611.03452}{arXiv:2611.03452}, 2026.
\end{thebibliography}
\end{document}